\documentclass[11pt,a4paper]{article}
\usepackage[margin=25.4mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{color}
\definecolor{linkblue}{rgb}{0.05,0.22,0.46}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{
  pdftitle={Real pencils and singularities in leaf closures on the complex projective plane},
  pdfauthor={Nuutti Kuosa},
  pdfsubject={Holomorphic foliations and exceptional minimal sets},
  pdfkeywords={holomorphic foliation, complex projective plane, leaf closure, real pencil},
  bookmarksnumbered=true
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\CP}{\mathbb P^2(\mathbb C)}
\newcommand{\RP}{\mathbb P^2(\mathbb R)}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\title{Real pencils and singularities in leaf closures\\on the complex projective plane}
\author{Nuutti Kuosa}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that every regular leaf of a quadratic holomorphic foliation
on the complex projective plane with a single singularity accumulates
at that point. This answers a question of Cerveau, D\'eserti, Garba
Belko and Meziani about their fourth normal form. A moving disk
along one arc of a pencil gives a half-plane constraint on a
transverse section. A symmetry of order three then forces the section
of a putative exceptional minimal set to be a singleton.

For real foliations of even degree we give a sign criterion when
the angular and vertical components have degrees at most one and two
in the fiber coordinate. It controls real tangencies and yields a strict contraction
of pairs in each half-plane of a putative minimal set's section. In degree two we
characterize the sign condition by the linearization at the center
and the parity of the local multiplicities at the other real
singularities, provided no real line of the pencil is invariant.
For $(y^2+t xz,z^2,x^2)$ this gives a single proof up to and
including the first positive collision of singularities. An independent appendix gives
two counterexamples to a covering lemma used in a proposed proof
of the general plane conjecture. One is a nonsingular suspension.
The other has six reduced singularities.
\end{abstract}

\section{Introduction}

Langevin, following Camacho, asks whether the closure of every
regular leaf of a singular holomorphic foliation on $\CP$ contains
a singular point \cite[questions B.2.1--B.2.2]{Lang}. Equivalently,
is the regular locus always free of exceptional minimal sets?
Closures here are in the ordinary
topology. We first treat the case of a unique singularity in degree two.
There is no reality assumption in this result.

\begin{theorem}\label{th:unique}
Let $\mathcal F$ be a degree two holomorphic foliation on $\CP$
with exactly one singular point $p$. Then $p$ belongs to the closure
of every regular leaf.
\end{theorem}

The classification in \cite[Theorem~1]{CDGM} leaves one model
without an invariant line. In the introduction, just after
Proposition~2, the authors ask whether this fourth model admits an
exceptional minimal set. They also discuss the real phase portrait
\cite[before Proposition~1.3 and in \S3]{CDGM}. Section~\ref{sec:unique}
gives a negative answer to the minimal-set question. The method is
to bound a section of a putative minimal set by three half-planes.
We apply the same bound to three images of the set. This avoids
assuming that the set itself is symmetric.

For a real quadratic field we use the linearization at one real
singularity and the multiplicities of the others. At an isolated singularity $q$ write
\[
 \mu_q=\dim_{\C}\mathcal O_{\CP,q}/(F_1,F_2),
\]
where $(F_1,F_2)$ represents the foliation in local holomorphic
coordinates with no common factor. This length is unchanged by
coordinate changes and multiplication by a holomorphic unit.

\begin{theorem}\label{th:quad}
Let $Q$ be a real homogeneous quadratic vector field on $\C^3$
with finite projective singular set $S$. Let $p\in S$ be real and let
$F=(F_1,F_2)$ be a real local generator at $p$ whose components have
no common nonunit factor. Suppose its Jacobian $J=DF(p)$ satisfies
\[
     (\operatorname{tr}J)^2-4\det J\le 0
\]
and that $\mu_q$ is even for every other real $q\in S$.
Then every regular leaf closure meets $S$.
\end{theorem}

A real change of generator scales the discriminant by a positive
factor. If $p$ is the only real singularity, the parity
condition is empty. The discriminant condition covers a nonreal
conjugate pair of eigenvalues and a repeated real eigenvalue.
The conclusion concerns complex leaves, including those disjoint
from $\RP$. The proof uses Theorem~\ref{th:sign}, a sign test for
real pencils in even degree. In degree two, the local length at each
other real singularity counts the order of a zero of the sign function
when no real pencil line is invariant.
Throughout, a projective singularity is a point $[P]$
where $Q(P)$ is collinear with $P$, including $Q(P)=0$.

\begin{theorem}\label{th:family}
For the foliation induced by
\[
 X_t=(y^2+t xz,z^2,x^2),\qquad
 0\le t\le t_*=\frac72\left(\frac25\right)^{5/7},
\]
every regular leaf closure contains a singularity. There are seven
distinct singularities for $0\le t<t_*$ and six at $t=t_*$.
\end{theorem}

In particular this covers the interval $[0,1]$.
At $t=t_*$ a second real singularity appears. Its local algebra has
length two, so Theorem~\ref{th:quad} applies at the collision itself.
Section~\ref{sec:triple} gives a family without invariant algebraic
curves in which three real double points occur at $\kappa=1/2$.

\paragraph{Related work.}
Camacho, Lins Neto and Sad \cite[\S1]{CLS} proved fundamental
intersection and uniqueness results for minimal sets. Bonatti,
Langevin and Moussu \cite{BLM} obtained a loop with hyperbolic linear
holonomy in a hypothetical exceptional minimal set. Local contraction
at one fixed point leaves open a global issue. We will transport a
whole compact transversal section \emph{onto itself}, so that a strictly
contracted pair could not have maximal separation in the image.
Movasati and Vieira \cite{MV} studied real cycles in relation to this
problem and excluded one-sided real cycles in even degree. Our
argument also has to deal with two-sided real orbits and with
transversals disjoint from the real plane.

At $t=0$ Theorem~\ref{th:family} concerns the quadratic Jouanolou
foliation and gives a proof without computer assistance.
Camacho and de Figueiredo \cite{CF} used interval
arithmetic to treat Jouanolou foliations in degrees two through
five. For structural stability see Alvarez and Deroin \cite{AD} in
degree two and Gehlawat \cite{GeS} in every degree $d\ge2$.
Corr\^ea and Reis
\cite[Theorem~3 and Corollary~28]{CR} give bounds in every degree
and persistence under small perturbations. Their Theorem~13 uses
a test curve disjoint from the singularities. Every line in our pencil
passes through a singularity. Gehlawat \cite[Theorem~1.1 and
Corollary~1.2]{Ge} states the stronger conclusion of accumulation at
all singularities under potential compatibility and for the Jouanolou
stability component. Whether the simple-root part of our path lies
in this component is a separate question. The point here is the
explicit closed interval, including the collision. The case $t=0$
and sufficiently small perturbations were already known. At $t_*$
the nonhyperbolic singularity violates the hyperbolicity assumption
of \cite[Definition~2.1]{Ge}.

Ivashkovich \cite[Theorem~1]{Iv} announced an affirmative answer
to the general plane question. Dinh and Sibony \cite[Problem~5.1]{DS}
subsequently posed the problem, and Gehlawat \cite[Introduction]{Ge}
describes it as open. Appendix~\ref{app:tube} gives two
counterexamples to \cite[Lemma~3.3]{Iv} on product surfaces and
identifies the step in the proposed plane proof that uses the
covering argument. Neither example decides the plane conjecture.
All our plane results are independent of the appendix.

\section{Minimal sets and pencil coordinates}\label{sec:pencil}

Let $Q=(Q_1,Q_2,Q_3)$ be homogeneous of degree $n\ge2$ with finite
projective singular set $S$. We first recall the compactness argument,
including the obstruction we will use on a pencil line.

\begin{lemma}\label{lem:min}
If some regular leaf closure misses $S$, there exists a nonempty
minimal compact saturated set $M\subset\CP\setminus S$. It meets every
projective line. If a line $L$ through $x\in M$ is transverse to the
leaf at $x$, then $x$ is not isolated in $L\cap M$.
\end{lemma}

\begin{proof}
A leaf closure is saturated off $S$. Indeed in a flow box, if points
on the leaf approach a regular point then the corresponding plaques
accumulate on its entire plaque. Continue along the leaf of the limit
point. Inside the closure in the hypothesis, compactness gives a
minimal nonempty compact saturated subset by intersecting chains.
If this set missed a line, the squared Euclidean norm in the
complementary affine plane would attain a maximum on a complex
plaque, contrary to strict subharmonicity.

An isolated transverse intersection would give a relatively open
plaque in $M$. Projection along plaques identifies any two small
transversals through the point, including their intersections with $M$.
Local holonomy along a leaf gives a homeomorphism
between small transversals, carrying their intersections with $M$
onto each other by saturation. Thus isolation persists along the
leaf, which is therefore open in $M$. Its complement is closed and
saturated, hence empty. The local single-plaque property would make
$M$ a compact embedded regular leaf $C$.

The Camacho--Sad index formula \cite{CS} precludes such a leaf,
since $C^2>0$. Here is a direct residue argument. Take a linear
form $\ell$ not identically zero on $C$. The meromorphic one-form
\[
 \eta=\frac{\det(P,Q(P),dP)}{\ell(P)^{n+2}}
\]
descends to projective space, since a local change of lift $P\mapsto gP$
multiplies numerator and denominator by $g^{n+2}$. In a flow box with
transverse coordinate $v$ write $\eta=G\,dv$. Fix a local holomorphic
lift, for example $P=(x,y,1)$. Then the numerator of $\eta$ is
$(Q_1-xQ_3)\,dy-(Q_2-yQ_3)\,dx$. It is nonzero off $S$, and the
same holds in the other affine charts. Thus the numerator of $G$
in this representation is nonvanishing along $C$. On overlaps the
restrictions $G|_C$ differ by locally constant nonzero factors, since
changes of transverse coordinate depend only on $v$. Thus
$d(G|_C)/(G|_C)$ defines a meromorphic differential on $C$.
Each zero of $\ell$ on $C$ of order $k$ gives residue $-(n+2)k$,
and there are no other poles. There is at least one such zero by the
line intersection property. This contradicts the residue theorem.
\end{proof}

From now on $Q$ is real and $p=[0:0:1]\in S$, after a real
projective change of coordinates. Put $u=(\cos\theta,\sin\theta)$
and $Q_{12}=(Q_1,Q_2)$. The complex lines of the real pencil through
$p$, with $p$ removed, are parametrized by
\[
 D_\theta\setminus\{p\}=\{[u:w]:w\in\C\},\qquad
 (\theta,w)\sim(\theta+\pi,-w).
\]
We use the angular double cover, with $\theta$ modulo $2\pi$.
Define, evaluating $Q$ at $(u,w)$,
\begin{equation}\label{eq:def}
 R=u\cdot Q_{12},\qquad A=\det(u,Q_{12}),\qquad B=Q_3-wR .
\end{equation}
The dot product is bilinear. Subtracting $R\cdot(u,w)$, meaning the
scalar $R$ times the lift $(u,w)$, from $Q$ gives $(A u',B)$.
Complexifying $\theta$ locally gives holomorphic coordinates since
$\det(u,u')=1$. The leaf direction is therefore given by
\begin{equation}\label{eq:ode}
 \dot\theta=A,\qquad \dot w=B,\qquad
 \frac{dw}{d\theta}=\frac BA\quad(A\ne0).
\end{equation}
In particular the common zeros of $A,B$ are singular points.

For a putative $M$ as in Lemma~\ref{lem:min} put
$K_\theta=\{w:[u:w]\in M\}$. Each $K_\theta$ is nonempty.
Their union in the angular double cover is compact, since $|w|\to
\infty$ would give convergence to $p$. Wherever $A\ne0$ the last
equation in \eqref{eq:ode} transports the sections by saturation.
A solution staying in this compact set with $|A|$ bounded below
continues in either time direction by ordinary local existence.
If $A(\theta,\cdot)\equiv0$ for some real $\theta$, $D_\theta$ is invariant.
Lemma~\ref{lem:min} gives a point in $M\cap D_\theta$. The punctured
line $D_\theta\setminus S$ is a connected leaf, so saturation puts
it in $M$ and closedness gives $p\in M$, a contradiction. We may
exclude this case throughout.

\section{Quadratic foliations with a single singularity}\label{sec:unique}

\begin{proof}[Proof of Theorem~\ref{th:unique}]
Cerveau, D\'eserti, Garba Belko and Meziani
\cite[Theorem~1]{CDGM} classify quadratic foliations with just one
singularity over $\C$ up to projective equivalence. In their first
three models, put $\omega=x\,dy-y\,dx$. The defining forms are
\[
 x^2\,dx+y^2\omega,\qquad
 x^2\,dx+(x+y^2)\omega,\qquad
 xy\,dx+(x^2+y^2)\omega .
\]
At $(0,y)$ all three covectors equal $-y^3\,dx$, so the line
$x=0$ is invariant. The origin is the unique singularity
in each case. Lemma~\ref{lem:min} rules out a compact
regular minimal set, since such a set would meet this line at a
regular point and hence contain its regular part. This punctured
line is connected and its closure contains the singularity.
For their fourth model, consider
\begin{equation}\label{eq:f4}
 Q=(xz+y^2,-x^2,xy),\qquad p=[0:0:1].
\end{equation}
This is the saddle-node model of \cite[Proposition~1.2]{CDGM}.
The chart $z=1$ gives the defining form
$(x+y^2-x^2y)\,dy+x(x+y^2)\,dx$, as in \cite{CDGM}.
We prove transversality along one arc of the pencil. A moving disk
then confines the endpoint section to a half-plane. Three rotated
copies of this constraint force a single transverse intersection.

\medskip\noindent\emph{The fourth model.}
The unique singularity in \eqref{eq:f4} is $p$. In fact, for
$y=0$ collinearity forces $x=0$. In the chart $y=1$ with
$u=x/y$ and $v=z/y$, the local field is
\begin{equation}\label{eq:f4real}
 \dot u=D=1+uv+u^3,\qquad \dot v=u+u^2v .
\end{equation}
At $D=0$ we have $u\ne0$ and $\dot v=-u^4\ne0$.
Assume $M$ exists as in Lemma~\ref{lem:min}.

\medskip\noindent\emph{The arc has no tangencies on $M$.}
Use the real-time flow of \eqref{eq:f4real} on $M\cap\RP$ in this
chart. Its trajectories stay in the set by reality and saturation.
At a real point with $u<0$ and $D=0$,
$\dot D=u\dot v=-u^5>0$.
There can be no real point of $M$ with $u<0$ and $D\le0$.
Otherwise in negative time $D$ stays strictly negative after the
initial instant, since every crossing at $u<0$ is from negative to
positive in forward time. Thus $u$ increases backwards. Since $M$
avoids $p$, we have $|v|\le V$ on $M$ over the closed interval
from the starting $u$ to zero, for some $V<\infty$. Choose $u_1<0$
so close to zero that $D\ge1-V|u|-|u|^3>0$ for $u_1\le u<0$.
The backward trajectory remains in a compact part of the chart
$y=1$ with $u\le u_1$ and continues indefinitely.
On its nonempty compact alpha-limit set, $u$ is constant by
monotonicity. Invariance would then give $D=0$ throughout that set,
contrary to $\dot D>0$ at such points.

For real $u<0$, the equation $D=0$ forces $v$ real. Hence $D$
never vanishes on the sections of $M$ for $-\infty<u\le0$.
At the other endpoint use $s=y/x$, $w=z/x$, where
$\dot s=-1-s(w+s^2)$ is nonzero at $s=0$.

\medskip\noindent\emph{An endpoint inequality.}
Take any $[1:0:w_0]\in M$. Lift the closed arc from $s=0$ through
$s<0$ to $u=0$ starting at this point. The transversality just
proved is uniform on the compact part of $M$ over the arc.
In the $s$ chart this gives a local lift through $s=0$. On any
remaining compact interval of $u$, avoidance of $p$ bounds $|v|$ on
$M$ and transversality bounds $|D|$ away from zero. Saturation
therefore gives continuation along the entire arc. On the
overlap $s=1/u$ and $v=uw$.
Writing $u=-t$, we have a solution with finite $v(0)$ and
\begin{equation}\label{eq:f4ode}
 \frac{dv}{dt}=\frac{t(1-tv)}{1-tv-t^3},\qquad
 \lim_{t\to\infty}\frac{-v(t)}t=w_0 .
\end{equation}
Here $t$ is an arc coordinate. For $t>0$ put
\[
 e=t^{-3},\qquad Z=1+v/t^2-e=-D/t^3,\qquad b=\frac3{3+e}.
\]
With primes now denoting differentiation in $\log t$,
\[
 Z'=3+e-2Z-1/Z,\qquad b'=3b(1-b).
\]
In particular $Z\ne0$ and $0<b<1$. Set $X=\operatorname{Re} Z$
and $G=|Z|^2-bX$. The equality $G=0$ describes the circle
$|Z-b/2|=b/2$ through the origin. For small positive $t$, $G>0$ since
$Z\sim-t^{-3}$. Differentiation gives
\[
 (|Z|^2)'=2(3+e)X-4|Z|^2+2-4X^2/|Z|^2,\qquad
 X'=3+e-2X-X/|Z|^2.
\]
At a contact we would have $|Z|^2=bX$ and, since $Z\ne0$,
$X>0$. Substituting $3+e=3/b$ yields
\begin{align*}
 G'&=(2X-b)(3+e)-2bX+3-4X/b-b'X\\
   &=\frac{X}{b}(1-b)(2+2b-3b^2)>0 .
\end{align*}
A first contact from $G>0$ is impossible. As $t\to\infty$,
$Z=1-w_0/t+o(1/t)$ and $1-b=O(t^{-3})$. It follows that
\[
 0\le \lim_{t\to\infty}tG=-\operatorname{Re}w_0 .
\]

\medskip\noindent\emph{Rotating the constraint.}
For each cube root of unity $\zeta$ set
$T=\operatorname{diag}(1,\zeta,\zeta^2)$. The identity
$Q(TP)=\zeta^2 TQ(P)$ exhibits the known symmetry of order three
for $\zeta\ne1$, see \cite[Proposition~2.1]{CDGM}.
The map fixes $p$ and preserves the line $y=0$. The endpoint
inequality used only compactness, saturation and avoidance of $p$.
Applying it to $T(M)$ gives
$\operatorname{Re}(\zeta^2 w_0)\le0$ for all three roots.
These three real parts sum to zero. Hence $w_0=0$.
Thus $M$ meets $y=0$ in exactly one point, transversely.
This contradicts Lemma~\ref{lem:min}.
\end{proof}

\section{Expansion with several real poles}

We separate the part of the proof that does not require the degree
to be even or the pole to be unique.

\begin{proposition}\label{pr:mean}
In the real pencil coordinates of Section~\ref{sec:pencil}, suppose
that for every real $\theta$ the polynomial $A$ has constant degree
$k\ge1$ in $w$ with distinct real roots $h_1<\cdots<h_k$, and that
\begin{equation}\label{eq:poles}
 \frac BA=\alpha w+\beta+\sum_{j=1}^k\frac{\gamma_j}{w-h_j},
 \qquad \gamma_j=\frac{B(\theta,h_j)}{A_w(\theta,h_j)}\le0 .
\end{equation}
Here the coefficients are real functions of $\theta$, and
\eqref{eq:poles} entails $\deg_w B\le k+1$. Suppose some residue
is strictly negative on an open arc and the mean condition
$I=\int_0^{2\pi}\alpha(\theta)\,d\theta\ge0$ holds.
Then every regular leaf closure meets $S$.
\end{proposition}

\begin{proof}
Assume $M$ exists. The ordered roots and coefficients are smooth
and periodic. Fix $C>0$ with $|w-h_j|\le C$ on all the sections.
For a solution starting in a section with $y=\im w\ne0$ we have
\begin{equation}\label{eq:im}
 (\log|y|)'=\alpha-\sum_j\frac{\gamma_j}{|w-h_j|^2}
 \ \ge\ \alpha+C^{-2}\sum_j(-\gamma_j).
\end{equation}
On any bounded forward interval this keeps $|y|$ away from zero,
so compactness and the real-root hypothesis give continuation.
Every turn increases $\log|y|$ by at least the same positive constant.
This contradicts boundedness. Thus all $K_\theta$ are real.

At a point of a section where $A=0$, we have $B\ne0$, so $w$ is a
local leaf coordinate. There $\theta'(w)=0$ and
$\theta''(w)=A_w/B\ne0$. The local holomorphic solution is real on
the real axis by uniqueness and has a strict extremum there.
The open mapping theorem gives nearby real angles on the opposite
side of that extremum with nonreal preimages on the same plaque.
This contradicts reality of the sections.

Now $|A|$ has a positive minimum on the lifted sections. Two distinct
points of the same interval of $\R\setminus\{h_1,\ldots,h_k\}$
would remain in the corresponding moving interval and satisfy
\[
 (\log|w_1-w_2|)'=\alpha-
 \sum_j\frac{\gamma_j}{(w_1-h_j)(w_2-h_j)}
 \ \ge\ \alpha+C^{-2}\sum_j(-\gamma_j).
\]
Again this is impossible over arbitrarily many turns. Each section
has at most $k+1$ points, all transverse, contradicting
Lemma~\ref{lem:min}.
\end{proof}

The constant-degree hypothesis itself implies
$k\equiv n+1\pmod{2}$. Indeed the leading coefficient of $A$ changes
by the factor $(-1)^{n+1+k}$ after a half-turn, and cannot change
sign. The proof of Proposition~\ref{pr:mean} uses no additional
parity assumption.

\section{A sign test with one moving pole}

Suppose now that $n$ is even and that $A,B$ of \eqref{eq:def} have
the form
\begin{equation}\label{eq:one}
 A=aw+b,\qquad B=dw^2+cw+f,\qquad H=a(db^2-cab+fa^2).
\end{equation}
The letters $a,b,d,c,f$ denote real functions of angle. These degree
bounds always hold for $n=2$. More generally, write the local field at
$p$ as
\[
 F(X)=Q_{12}(X,1)-XQ_3(X,1),\qquad X\in\C^2 .
\]
If $F$ vanishes to order at least $n-1$, the bounds follow from
\[
 A=\det(u,w^n F(u/w)),\qquad B=-w\,u\cdot w^n F(u/w)
 \quad(w\ne0)
\]
by homogeneity. Indeed, the part of degree $j\ge n-1$ contributes
a factor $w^{n-j}$ in $w^nF(u/w)$. The term of degree $n+1$ is
radial, so it drops out of $A$ and contributes only a constant to $B$.

\begin{theorem}\label{th:sign}
Suppose $Q$ is real homogeneous of even degree $n\ge2$,
$S$ is finite, $p=[0:0:1]\in S$ and \eqref{eq:one} holds.
If $H$ does not change sign on the real
circle, every regular leaf closure meets $S$.
\end{theorem}

For $a\ne0$ write $h=-b/a$. Division gives
\[
 B/A=\alpha w+\beta+\gamma/(w-h),\quad
 \alpha=d/a,\qquad \gamma=B(\theta,h)/a=H/a^4.
\]
For comparison, the fourth model \eqref{eq:f4} has
$H=\cos^7\theta\sin\theta$, which changes sign. Thus its proof
uses a different argument.

In general $H$ encodes the sign of a residue without any division at
$a=0$. On an arc with $a\ne0$ the change $v=1/(w-h)$ gives the
Abel equation
\[
 v'=-\alpha v-(\alpha h+\beta-h')v^2-\gamma v^3 .
\]
Sign conditions on cubic coefficients are classical in real
limit-cycle theory \cite{AGP,GP}. For periodic solutions of complex
polynomial equations, including Abel equations, see \cite{CGM,Lloyd}.
Here the compact section need not consist of periodic points.
After $r=1/w$, we obtain
\[
 r'=\frac{-dr-cr^2-fr^3}{a+br}.
\]
In degree two the local field $F(X)$ has degree at most three,
with radial cubic part $-XQ_3(X,0)$. Its polar equation has precisely
the above form. The coefficients $(a,b,f,g,h)$ of
\cite[(6)]{GP} correspond to $(-d,a,-c,b,-f)$ here. Their
function $A$ in (7) is $-(db^2-cab+fa^2)$. Their Theorem~C(ii)
bounds real limit cycles when that function has one sign.
In the notation of \cite[(1.1)--(1.2)]{AGP} for $k=1$ the coefficients
$(\widetilde\alpha,\widetilde\beta,\widetilde\gamma,b,c)$ there are
$(-d,-c,-f,a,b)$ here. Thus their $A$ becomes
$-db^2-fa^2+acb$, and their product $bA$ is exactly $-H$.
Their Theorems~A(b) and B bound real noncontractible limit cycles.
We use this same sign condition to exclude a compact saturated set
of complex leaves.

\begin{proof}[Proof of Theorem~\ref{th:sign}]
Suppose $M$ exists. By even homogeneity
\[
 A(\theta+\pi,-w)=-A(\theta,w),\qquad
 B(\theta+\pi,-w)=B(\theta,w).
\]
An angle with $a=b=0$ would give an invariant pencil line, already
excluded. Hence $a$ is not identically
zero, as $b(\theta+\pi)=-b(\theta)$. Nor is $H$ identically zero,
since that would give a singular point $[u:-b/a]$ on every line
with $a\ne0$, contrary to finiteness of $S$. Reflecting the second
coordinate if necessary replaces $A(\theta,w)$ by $-A(-\theta,w)$
and $B(\theta,w)$ by $B(-\theta,w)$. This preserves \eqref{eq:one}
and replaces $H(\theta)$ by $-H(-\theta)$. Thus we may assume $H\le0$
everywhere and $H<0$ on an open arc.

\medskip\noindent\emph{The real part.}
Assume first that $M$ meets $\RP$. Lift this intersection to the
compact real part of the angular double cover over $M$. The real
flow $(\dot\theta,\dot w)=(A,B)$ preserves the lifted set and is
complete there by compactness. The antipodal involution also preserves
this set and reverses the flow by the half-turn identities above.
At any of its points with $A=0$ we
have $a\ne0$, $B\ne0$ and
\[
 \dot A=aB=H/a^2<0.
\]
Use the antipodal representative if necessary to start with $A\le0$.
This inequality persists forward. The omega-limit set of the orbit
is nonempty, compact and invariant in both time directions. It has
$A<0$ everywhere, since a point with $A=0$ would have $A>0$ in its
immediate past.

Consequently there is a complete orbit with $A$ uniformly negative.
Lifting its angle to $\R$ gives a bounded solution $w_-(\theta)$ of
$w'=B/A$ defined for every real angle. If $a(\theta_0)=0$, then
at $\theta_0$ and $\theta_0+\pi$ the respective values of $A$ are
$b(\theta_0)$ and $-b(\theta_0)$ independently of $w$, an
impossibility. Hence $a$ is nowhere zero.

The other representative yields $w_+(\theta)=-w_-(\theta-\pi)$
with $A$ uniformly positive. Thus $q_\pm=w_\pm-h$ have opposite
signs and are uniformly separated from zero. For a common upper
bound $C$ on $|q_\pm|$ we have
\[
 (\log|w_+-w_-|)'=\alpha-\frac{\gamma}{q_+q_-}
 \ \le\ \alpha+C^{-2}\gamma .
\]
The left side has bounded primitive. Integrating over arbitrarily
many turns forces $I\ge -C^{-2}\int_0^{2\pi}\gamma\,d\theta>0$.
Proposition~\ref{pr:mean} applies with $k=1$, a contradiction.
This proves $M\cap\RP=\varnothing$.

\medskip\noindent\emph{The nonreal sections.}
Now the compact lifted set stays uniformly away from the real axis
and from $A=0$. Each solution in the lift stays in its initial
half-plane since its imaginary part cannot cross zero.
Transport over $2\pi$ maps each half-plane part of
$K_\theta$ bijectively to itself, by continuation in both directions
and uniqueness. For two distinct solutions in the same half-plane set
\[
 D(w_1,w_2)=
 \frac{|w_1-w_2|^2}{\im w_1\,\im w_2}.
\]
For the half-plane distance $d_{\mathbb H}$ of curvature $-1$ this is
$2(\cosh d_{\mathbb H}-1)$. We claim that
\begin{equation}\label{eq:distance}
 \frac{d}{d\theta}\log D
 =H(\theta)\,
 \frac{|w_1-\overline{w_2}|^2}
 {|A(\theta,w_1)|^2\,|A(\theta,w_2)|^2}.
\end{equation}
Indeed, for $a\ne0$, putting $q_j=w_j-h$ and differentiating the
difference and the two imaginary parts gives
\[
 \gamma\left(|q_1|^{-2}+|q_2|^{-2}
      -2\operatorname{Re}\frac1{q_1q_2}\right)
 =\gamma\left|\frac1{q_1}-\frac1{\overline{q_2}}\right|^2 .
\]
Substitute $q_j=A(\theta,w_j)/a$. Both sides of
\eqref{eq:distance} are continuous even at the isolated zeros of
the nonzero trigonometric polynomial $a$.

The numerator on the right of \eqref{eq:distance} is positive.
Thus $D$ is nonincreasing and decreases strictly over a full turn
since $H<0$ on an open arc. If one half-plane section contained two points, its compactness
would give a pair with maximal positive $D$. Their preimages under
the return map would have larger $D$, which is impossible. Each
line now meets $M$ transversely in at most two points, contradicting
Lemma~\ref{lem:min}.
\end{proof}

The algebra in \eqref{eq:distance} has a direct precedent.
In the cross-ratio computation of \cite[p.~627, proof of
Theorem~A(b)]{AGP}, take
$(r_1,r_3,r_4,r_5)=(1/w_1,1/\overline{w_2},1/\overline{w_1},1/w_2)$.
Their cross-ratio
$(r_1-r_5)(r_3-r_4)/((r_1-r_4)(r_3-r_5))$
becomes $-D/4$, so its logarithmic derivative
gives \eqref{eq:distance}. This substitution uses the algebraic
identity, without the real ordering or periodicity of the four
solutions used there. Here periodicity is required only of the
section as a set.

On an arc where $a\ne0$ and $\gamma<0$ the affine substitution
$w=sU+l$, $s'=\alpha s$, $s>0$, $l'=\alpha l+\beta$, followed by
$d\tau/d\theta=-\gamma/(2s^2)$, gives
$dU/d\tau=-2/(U-(h-l)/s)$. This is the reverse chordal Loewner
equation, cf.\ \cite[eq.~(2)]{Lind}. Formula~\eqref{eq:distance}
avoids a singular time change and allows an argument on the full
circle. It also avoids having to establish a holomorphic self-map
of the entire half-plane to invoke Schwarz--Pick. Continuation on
the compact section suffices.

\section{Applications of the sign test}

\subsection{Local multiplicity and the sign of the pencil}\label{sec:parity}

\begin{proof}[Proof of Theorem~\ref{th:quad}]
Center the pencil at $p$. An invariant real line of the pencil
gives the conclusion by Section~\ref{sec:pencil}. Otherwise $b\ne0$ whenever
$a=0$. In degree two the expansion of $F$ at $p$ gives
\[
 a=\det(u,Ju),\qquad d=-u\cdot Ju.
\]
If $J$ is scalar, $a$ vanishes identically. Since
$b(\theta+\pi)=-b(\theta)$, some line is invariant, a case already
settled. In the remaining cases the discriminant assumption gives
at most one projective direction with $a=0$.

For $a\ne0$ put $h=-b/a$. We have
\[
 A=a(w-h),\qquad H=a^3 B(\theta,h).
\]
Thus a zero of $H$ here gives the real singularity $q=[u:h]$.
Conversely every real singularity other than $p$ arises this way,
since $A=b\ne0$ on a direction with $a=0$. Near such a $q$ the
lift $P=(u,w)$ satisfies $\det(P,\partial_\theta P,\partial_wP)=1$.
Thus the chart with complex $\theta$ is locally biholomorphic, and
$(A,B)$ represents the projective field by \eqref{eq:ode}. Changing
the lift multiplies this pair by a unit and preserves the local length.
A common nonunit factor would contradict isolation.
With $s=\theta-\theta_q$ we get
\[
 \mathcal O_{\CP,q}/(A,B)
 \simeq \C\{s\}/\big(B(\theta_q+s,h(\theta_q+s))\big).
\]
Indeed $a$ is a unit, so quotienting by $A$ substitutes $w=h$.
Consequently
\[
             \operatorname{ord}_{\theta_q} H=\mu_q .
\]
Each of these zeros has even order and preserves the sign.

Under a half-turn $a,d,f$ are unchanged and $b,c$ change sign.
Hence $H$ descends to the projective circle. It is real analytic
and not identically zero by finiteness of $S$. Removing at most one
direction from this circle leaves a connected set. On that set all zeros preserve
the sign, and at the omitted direction $H$ vanishes. The conclusion
follows from Theorem~\ref{th:sign}.
\end{proof}

\paragraph{Scope of the test.}
In the absence of an invariant real pencil line the two conditions
of Theorem~\ref{th:quad} are also necessary for $H$ to have one
weak sign. The order formula gives necessity of the parity condition.
For distinct real eigenvalues take an eigendirection of a nonzero
eigenvalue $\lambda_1$. With $u$ a unit eigenvector and $\lambda_2$
the other eigenvalue, $a'=\lambda_2-\lambda_1$ there by differentiation
in the basis $(u,u')$. Thus $a$ has a simple zero, $d=-\lambda_1$
and $b\ne0$, so $H$ changes sign. This converse concerns the sign
test alone.

A nonzero nilpotent $J$ illustrates a restriction on the hypotheses.
In an oriented orthonormal basis write $J(x,y)=(\nu y,0)$, $\nu\ne0$.
Then $a=-\nu\sin^2\theta$ and $d=-\nu\sin\theta\cos\theta$.
If there is no invariant real pencil line, $b(0)\ne0$ and $H$ has
order three at zero. Periodicity forces another sign change and hence
an odd multiplicity away from $p$. Thus in the nilpotent case the
hypotheses of Theorem~\ref{th:quad} force an invariant line.
Without such a line, zero discriminant under these hypotheses
therefore requires a nonscalar Jordan block with nonzero eigenvalue.

\subsection{The interval through the first collision}

\begin{proof}[Proof of Theorem~\ref{th:family}]
There are no singularities with $x=0$, since collinearity forces
first $y=0$ and then $z=0$. In the chart $x=1$ the local field is
\[
 \dot u=v^2-u(u^2+tv),\qquad \dot v=1-v(u^2+tv).
\]
Call the two components $G_1,G_2$. At a zero $v$ is a unit, so we may replace
$G_1$ by $vG_1-uG_2=v^3-u$. Substituting $u=v^3$ in $G_2$ gives the
local ideal identity
\[
 (G_1,G_2)=(u-v^3,p_t(v)),\qquad p_t(v)=v^7+t v^2-1 .
\]
Thus the singularities are $(v^3,v)$ for roots $v$ of $p_t$, and
their local multiplicities equal the corresponding root multiplicities.

A multiple root satisfies
$v^7=-2/5$ and $t=-7v^5/2$. For positive $t$, both $v^5$ and
$v^7$ are negative real. Thus $v^2=v^7/v^5=7/(5t)>0$ and $v<0$.
This gives
precisely $t=t_*$, and the root is double since
$p_t''(v)=35v^5\ne0$ there. The positive root is unique and varies
smoothly even at $t_*$, since $p_t'(v)=7v^6+2tv>0$ for $v>0$.
Negative roots occur when $t=s^2+s^{-5}$ with $s=-1/v>0$, whose
minimum is $t_*$ at $s=(5/2)^{1/7}$.

In the chart $z=1$ with coordinates $(X,Y)$ the field is
\[
 \dot X=Y^2+tX-X^3,\qquad \dot Y=1-X^2Y.
\]
The positive singularity is $(r,b_0)$ with $r\ge1$,
$b_0=r^{-2}$ and $t=r^2-r^{-5}$. Its linearization and discriminant
are
\[
 J=\begin{pmatrix}t-3r^2&2b_0\\-2rb_0&-r^2\end{pmatrix},
 \qquad
 (\operatorname{tr}J)^2-4\det J
   =r^4(1-14\delta+\delta^2),\quad \delta=r^{-7}.
\]
We have $1/13<\delta\le1$ throughout the closed interval. Indeed,
\[
 t_*\le (8/7)^2+(7/8)^5<37/20,\qquad
 (7/10)^7+(37/20)(7/10)^2<1.
\]
Thus $p_t(7/10)<0$ and the unique positive root $1/r$ exceeds $7/10$.
Also
$(7/10)^7>1/13$. The discriminant is negative since
$1-14\delta+\delta^2\le1-13\delta$.

Use the positive singularity as the center in Theorem~\ref{th:quad}.
There are no other real singularities for $0\le t<t_*$. At $t=t_*$
the only other real singularity corresponds to the negative double
root. By the ideal identity its local multiplicity is two. Thus
the same parity criterion applies on the entire closed interval.
\end{proof}

The positive parameters cannot be removed by projective conjugacy to
the initial foliation. At a simple root the trace and determinant of
the linearization in the $x=1$ chart are $-(3+v^7)/v$ and
$(2+5v^7)/v^2$. The ratio
$(\operatorname{tr}J)^2/\det J$ is invariant under conjugacy and
rescaling of the local field. It equals $16/7$ at all seven points
when $t=0$. At the positive point for $t>0$ its difference from
$16/7$ is
\[
 \frac{(\delta-1)(7\delta-31)}{7(2+5\delta)}>0 .
\]
This calculation excludes projective conjugacy. We make no claim
about topological equivalence.

\subsection{Three simultaneous double points}\label{sec:triple}

The parity hypothesis can hold at several other real singularities
at once, even in the absence of invariant algebraic curves. Consider
\[
 Q=(-yz+x^2-y^2,\ xz-2xy,\ \kappa(x^2+y^2)),\qquad \kappa\ge1/2 .
\]
On the real chart $z=1$ the equation for $\xi=x+iy$ is
$\dot\xi=i\xi+\overline\xi^{\,2}-\kappa\xi|\xi|^2$. This has the
form of the standard approximating system for the $1:3$ resonance
\cite[(9.80)]{Kuz}, with $(\beta_1,\beta_2)=(0,1)$ and cubic
coefficient $-\kappa$. We study its complex projective foliation.
At $p=[0:0:1]$ the linearization is a quarter-turn. On the pencil
\[
 A=w-\sin 3\theta,\qquad B=\kappa-w\cos 3\theta,\qquad
 H=\kappa-\tfrac12\sin 6\theta .
\]
Thus $p$ is the only real singularity for $\kappa>1/2$. At
$\kappa=1/2$ the three directions $\pi/12+j\pi/3$, $j=0,1,2$,
give zeros of order two modulo $\pi$. Each yields a real singularity
of multiplicity two by the local order formula in
Section~\ref{sec:parity}.

For a direct finiteness check put $u=x+iy$, $v=x-iy$. The components
in these coordinates are $izu+v^2$, $-izv+u^2$ and $\kappa uv$.
Thus $uv=0$ gives only $p$. Normalize $uv=1$ elsewhere and put
$u=t$, $v=t^{-1}$. The singularity equations are
\[
  z=(t^3-t^{-3})/(2i),\qquad t^{12}-4i\kappa t^6-1=0 .
\]
At $\kappa=1/2$ the polynomial is $(t^6-i)^2$ and $t,-t$ give the
same projective point. Together with the simple point $p$ these
three double points have total multiplicity $1+3\cdot2=7$.
For $\kappa>1/2$ the quadratic in $t^6$ has distinct nonzero roots.
Eliminating $z$ on this local double cover gives six simple nonreal
points besides $p$. Theorem~\ref{th:quad} applies
throughout. At $p$ the eigenvalue ratio is $-1$. Thus the
hyperbolicity required in \cite[Definition~2.1]{Ge} fails for every
parameter.

An invariant algebraic curve would already rule out an exceptional
minimal set by the intersection property of \cite[Proposition~1]{CLS}.
We show that there is no such curve. We use the product of transforms
of a Darboux polynomial as in \cite[\S2]{MMNS}.
The homogeneous derivation is
\[
 Q=zL+D+\kappa uv\,\partial_z,\qquad
 L=i(u\partial_u-v\partial_v),\qquad D=v^2\partial_u+u^2\partial_v .
\]
An invariant irreducible curve with homogeneous equation $P=0$
would satisfy $QP=\ell P$ for a linear form $\ell$, possibly zero.
The rotation $(u,v,z)\mapsto(\omega u,\omega^{-1}v,z)$ for a primitive
cube root $\omega$ commutes with $Q$. Multiply the three rotated
copies of $P$ and multiply the product by its complex conjugate in
the original real coordinates. The linear forms add under products.
Summing over the rotations cancels the $u,v$ terms and conjugation makes the
remaining coefficient real. We obtain $QG=\lambda zG$ with
$\lambda\in\R$ and $G$ homogeneous of degree $m>0$.

Write $G=\sum_{r=j}^m z^{m-r}g_r(u,v)$ with $g_j\ne0$, setting
$g_r=0$ outside this range. Comparing the coefficient of $z^{m+1-r}$
for $j\le r\le m+1$ gives
\[
 (L-\lambda)g_r+Dg_{r-1}+\kappa(m-r+2)uv\,g_{r-2}=0.
\]
At $r=j$, the eigenvalues of $L$ on monomials are purely imaginary,
so $\lambda=0$, $j=2a$ and we may scale $g_j=(uv)^a$.
If $j=m$, the next equation gives $Dg_m=0$, impossible since $m>0$.
If $j<m$, then $Lg_{j+1}=-Dg_j$ is symmetric in $u,v$.
Since $L$ anticommutes with their interchange and is invertible
in odd degree, $g_{j+1}$ is antisymmetric. So is $Dg_{j+1}$.
In the equation for $r=j+2$, neither $Lg_{j+2}$ nor $Dg_{j+1}$
has a term in $(uv)^{a+1}$. Its coefficient in the last term is
$\kappa(m-j)\ne0$, a contradiction. This exclusion of invariant
curves uses only $\kappa\in\R\setminus\{0\}$.

\subsection{A loss of degree and a two-pole example}

Put $N=x^2+y^2$. The quadratic field
\[
 Q=(xz+y^2,(x+y)z,-N)
\]
has a nonscalar Jordan linearization with eigenvalue one at $p$.
On $N=1$ the pencil has
\[
 A=x^2w-y^3,\qquad B=-(1+xy)w^2-xy^2w-1.
\]
For real directions $B<0$ on the real axis, since
$1+xy\ge1/2$ and $x^2y^4\le1$. Thus $p$ is the only real
singularity and at $x=0$ the term linear in $w$ in $A$ disappears.
Theorem~\ref{th:quad} applies with discriminant zero, whereas
Proposition~\ref{pr:mean} requires constant degree.

For a cubic example set
\[
 Q_{12}=(z^2-N)(-y,x)+\tfrac14 z(x^2,0),\qquad Q_3=-zN+y^3/4.
\]
On $N=1$ we get
\[
 A=w^2-1-x^2yw/4,\qquad B=-w-x^3w^2/4+y^3/4 .
\]
In each real direction $A$ has two roots $h$ of opposite signs
with $1/2<|h|<2$, by evaluation at $\pm 1/2$ and $\pm 2$.
Since $|h|(1-|h|/4)>1/4$, $B(h)$ has sign opposite to $h$.
Both residues are strictly negative and $\alpha=0$, so
Proposition~\ref{pr:mean} applies.
This realizes equality in the mean condition.
\par
The cubic has no invariant complex line. The pencil lines are
checked below. A nonreal invariant line would meet its conjugate at
a real singularity, necessarily $p$ since the two residues never
vanish. A real line $z=L=\lambda x+\mu y$ would require the identity
\[
 4(L^2-N)(-\lambda y+\mu x)+\lambda L x^2+4LN-y^3=0.
\]
The case $L=0$ fails. Evaluating at $(\mu,-\lambda)$
gives $\lambda^3=4(\lambda^2+\mu^2)^2$, hence
$0<\lambda\le1/4$. The $x^3$ coefficient then gives
$4\mu(1-\lambda^2)=\lambda^2+4\lambda$, so $\mu>0$.
But the $x^2y$ coefficient
$4\lambda(1-\lambda^2)+8\lambda\mu^2+\lambda\mu+4\mu$
is strictly positive.

Here are the finiteness checks in both cases. No line through $p$ is
invariant. Indeed the displayed $A$ is never identically zero for
a complex direction with $N=1$. At $N=0$ its unnormalized version
is $x^2w-y^3$ in the quadratic example and $-x^2yw/4$ in the
cubic example. A singular curve would therefore project dominantly
onto the pencil. This is impossible near the direction $(1,0)$,
where $A$ has full degree and its roots are disjoint from the zeros
of $B$. The same disjointness holds nearby by continuity of roots.

\subsection{Higher even degrees}

For every $m\ge2$ set $N=x^2+y^2$ and $0<\varepsilon<1$.
Consider the degree $2m$ field
\[
 Q_{12}=zN^{m-1}(-y,x)+\varepsilon(x^{2m},0),\qquad
 Q_3=-N^m-z^2N^{m-1}.
\]
At $p=[0:0:1]$ the local order is at least $2m-1$. On the real
pencil let $(x,y)=u$. Then $A=w-h$, $h=\varepsilon yx^{2m}$ and
\[
 H=B(\theta,h)=-1-\varepsilon^2 x^{4m}(y^2+xy)<0
\]
since $xy\ge-1/2$. This also proves finiteness of $S$. Indeed
outside $N=0$ we can normalize $N=1$ over $\C$ and the two
singularity equations reduce to $w=h$ and the vanishing of the
displayed polynomial on the irreducible affine conic. It is not
identically zero there. At $N=0$ away from $p$, the vector
$(\varepsilon x^{2m},0,0)$ is not radial.

There is no invariant complex line. For a line through $p$ with
$N\ne0$ in its direction, $A$ has leading coefficient one after
normalization. In the two isotropic directions the determinant is
$-\varepsilon yx^{2m}\ne0$. For a line $z=\lambda x+\mu y$ tangency
would require $Q_3=\lambda Q_1+\mu Q_2$ identically on it.
Setting $N=0$ forces $\lambda=0$, and then setting $y=0$ gives
$-x^{2m}=0$ identically, a contradiction.
Here $\alpha=-1$, so $I=-2\pi$. Theorem~\ref{th:sign} applies
even though the mean condition of
Proposition~\ref{pr:mean} fails. We make no assertion about
invariant algebraic curves of higher degree.

\paragraph{Scope.}
The sign test is sufficient. A general complex foliation need not have
a real structure, and a real pencil may have nonreal poles or residues
of both signs. For a foliation with several singularities the sign test
does not identify which one is approached by a given leaf.

\clearpage
\appendix
\section{Covering obstructions on product surfaces}\label{app:tube}

We use notation local to this appendix. All references to
Ivashkovich \cite{Iv} are to arXiv version~1. Line numbers refer
to the file \texttt{poincare1.tex} in that version.
For a transverse disk $D$ write $P_D$ for its saturation, the union
of the leaves meeting $D$. Starting from the universal covers of
these leaves, \cite[\S3.2]{Iv} uses a contracting holonomy germ to
construct an expanded domain over the complex line, with a projection
$p$ onto $P_D$. Lemma~3.3 there asserts that automorphisms preserving
$p$ act transitively on each fiber. The hypotheses (lines 2137--2146)
are hyperbolic holonomy of the central leaf, hyperbolicity of all
leaves meeting $D$, a Hausdorff Rothstein expanded domain, and
continuity of the leafwise metric upstairs. Both examples also
satisfy nefness, used in the discussion preceding the lemma.
In \cite[\S3.3]{Iv} this continuity is defined by evaluating the
infinitesimal norm on local tangent fields (lines 2121--2123).

We compute the expansion for two suspensions. In both, a local change
of sheets would have to extend through a pole to give the asserted
automorphism. The first example also tests the statement on minimal
sets in \cite[Corollary~5]{Iv}. The second has a nonempty singular set.

\subsection{A nonsingular suspension}\label{app:regular}

For background on Riccati suspensions and continuation of holonomy
maps see Calsamiglia, Deroin, Frankel and Guillot \cite{CDFG}.
Calsamiglia, Deroin, Heu and Loray \cite[p.~161]{CDHL} asked
separately about real and discrete monodromy for irreducible
connections on a trivial holomorphic bundle. Biswas, Dumitrescu
and S.~Heller \cite{BDH} obtained real monodromy. We use the
Fuchsian case proved in \cite{BDHH}.

\begin{proposition}\label{pr:tube}
There is a nonsingular holomorphic foliation on a product
$X=S\times\mathbb P^1$, with $S$ a compact Riemann surface of genus
two, and a transverse disk $D$ with the following properties.
\begin{enumerate}
\item The saturation of $D$ is $X$. All leaves are hyperbolic, the
leafwise Poincar\'e metric is smooth, and the central leaf has
contracting holonomy.
\item The expanded domain of \cite[\S3.2]{Iv} is the Hausdorff
Rothstein product $\Delta\times\C$. Its projection $p$ onto $X$
is a surjective local biholomorphism. It is not a covering, and
two points of a fiber need not be related by an automorphism
$\phi$ with $p\circ\phi=p$.
\item There is a proper compact minimal saturated set that is
neither type of product fiber.
\end{enumerate}
\end{proposition}

\begin{proof}
By \cite[Theorem~0.1]{BDHH} one can choose $S$ of genus two and
a holomorphic connection on the trivial rank two holomorphic bundle
over $S$ with Fuchsian monodromy. Such a connection is flat by
dimension. Projectivize its horizontal foliation. In a flat frame
on the universal cover $\Delta$ of $S$ we have
\[
 q:\Delta\times\mathbb P^1\longrightarrow X,\qquad
 g(u,z)=(gu,\rho(g)z),\quad g\in\Gamma,
\]
where $q$ is the universal covering, $\Gamma$ is the deck group of
$\Delta\to S$, and $\rho$ is the projective action in this frame.
We use a left deck action, so $\rho$ is a homomorphism. The slices
$z=\mathrm{constant}$ project to leaves. The canonical bundle of the
foliation is pulled back from $S$ and is nef. The group $\rho(\Gamma)$
is conjugate to a discrete, cocompact, torsion-free subgroup of
$\mathrm{PSL}(2,\R)$ by the meaning of Fuchsian in \cite[p.~590]{BDHH}.
Thus every nonidentity element is hyperbolic. The action need not
uniformize the given complex structure of $S$.

The covering obstruction alone would already follow by suspending
a uniformizing representation. A lift to $\mathrm{SL}(2,\R)$ gives
a flat rank two bundle whose projectivization is a smooth projective
ruled surface \cite[p.~590]{BDHH}. The point of the existence theorem
is to realize the example on a \emph{holomorphic product}.

Choose coordinates in which the action is real and $a,b\in\Gamma$
such that
\[
 A=\rho(a):z\longmapsto\alpha z,\quad 0<\alpha<1,\qquad
 B=\rho(b),\quad B\{0,\infty\}\cap\{0,\infty\}=\varnothing .
\]
Indeed, diagonalize a nonidentity hyperbolic element. There is
another element with disjoint fixed points. Otherwise the group
would preserve the first pair, since two hyperbolic elements in a
discrete group cannot share just one endpoint. To see the latter,
put the common endpoint at infinity and conjugate an affine map
with nonzero translation by powers of the dilation. This gives
distinct elements converging in the group of M\"obius maps.
Preserving the pair is impossible since distance to the geodesic
joining the pair would descend to an unbounded function on a compact
quotient. A high power of the second element gives $B$.

Write $[u,z]=q(u,z)$, fix $u_0\in\Delta$ and take $D$ to be a small
disk about $0$ in the transversal $z\mapsto[u_0,z]$. We may take
the auxiliary metric to be a flat product near its center. Every orbit
enters $D$ by iteration of $A$, first applying $B$ if starting at
infinity. The leaf through $[u_0,z]$ is the quotient of $\Delta$
by the stabilizer of $z$ in $\Gamma$, so it covers $S$. Its
Poincar\'e metric is pulled back from $S$. The loop under a path
from $u_0$ to $au_0$ induces $A^{-1}$ since $[au_0,z]=[u_0,A^{-1}z]$.
Its reverse gives the contraction $A$. In the convention of
\cite[\S3.1]{Iv}, the local change of sheets from $(u_0,0)$ to
$(au_0,0)$ acts on the transversal by $A$ itself.

\medskip\noindent\emph{The expanded domain.}
The universal leafwise covering domain over $D$ is $\Delta\times D$
with projection $q$ restricted to it. Indeed, paths in a leaf starting
on the transversal lift from $(u_0,z)$ to the horizontal disk.
The lifted endpoint parametrizes the homotopy class relative to the
endpoints, and depends continuously on the path in the uniform topology.
Conversely, the straight segments from $u_0$ to $u$ in $\Delta$ at
height $z$ project to continuously varying representatives. This
identifies the quotient topology. The coordinates are holomorphic
by local inversion of $q$.

This change of sheets extends as
$\widetilde A(u,z)=(au,\alpha z)$, with $q\widetilde A=q$.
Rescale $D$ to radius $R=\alpha^{-2}$ and set
$\delta=\alpha(1-\varepsilon)$ with $0<\varepsilon<1-\alpha$.
Start with the full $\Delta\times D$ as in \cite[Theorem~2(i)]{Iv}.
In the gluing of
\cite[\S3.2]{Iv} attach only annuli in the transverse coordinate.
Place the annular copy of index $n\ge1$ by $\widetilde A^{-2n}$.
Denote its transverse image by $E_n$ and the initial annulus in $D$
by $E_0$. Thus for $n\ge0$
\[
 E_n=\{z:\alpha^{-2n}\delta<|z|<\alpha^{-2n}R\}.
\]
In the coordinates of annulus $n$, the overlap with annulus $n+1$ is
$\alpha^{-2}\delta<|z|<R$. The prescribed map $\widetilde A^2$
identifies this with $\delta<|z|<1$ in the next copy. The placements
agree there, and nonconsecutive copies are disjoint since
$\delta>\alpha^2$. After $n$
attachments we obtain the full transverse disk of radius
$\alpha^{-2n-2}$, with no further identifications. Thus
\[
 \bigcup_{n\ge0}\widetilde A^{-2n}(\Delta\times D)
   =\Delta\times\C,\qquad p=q|_{\Delta\times\C}.
\]
In particular the domain is Hausdorff and its leafwise metric is
the disk metric, independent of the second coordinate.
It is Rothstein in the sense of \cite[Definition~2.6]{Iv}.
Indeed, for a foliated immersion $(s,t)\mapsto(f(s,t),k(s))$ of a
bidisk whose leaf slices extend immersively to $|t|<R'$, the Taylor
coefficients of $f$ in $t$ are holomorphic in $s$ and bounded by
$r^{-j}$ in degree $j$ for every $1<r<R'$, since the extensions
take values in $\Delta$. The series extends jointly.
The derivatives $k'$ and $f_t$ remain nonzero by the original
immersion and the slice hypothesis.

\medskip\noindent\emph{The obstruction.}
The map $p$ is onto since $P_D=X$. The path $[u_0,t/(1-t)]$,
$0\le t<1$, extends in $X$ to $[u_0,\infty]$. Its lift starting at
$(u_0,0)$ escapes, so $p$ is not a covering.

To test transitivity directly, write $U=\Delta\times\C$ and
$j:U\hookrightarrow\Delta\times\mathbb P^1$ for the inclusion.
If $p\phi=p$, then $j\phi$ and $j$ lift the same map under $q$.
At a chosen point $x_0\in U$ their values differ by a unique deck
transformation $g$, so $j\phi=gj$ on the connected domain $U$ by uniqueness of lifts.
Since $gU=U$ exactly when $\rho(g)$ fixes infinity, this proves
\[
 \operatorname{Aut}_p(U)=
 \{g|_U:g\in\Gamma,\ \rho(g)\infty=\infty\}.
\]
Set $h=a^m b a^{-m}$ and $T=\rho(h)$. We have
$T(0)=\alpha^m B(0)$ and $s=T^{-1}(\infty)=\alpha^m B^{-1}(\infty)$.
Choose $m$ so large that both lie in $D$. The points
\[
 (u_0,0),\qquad (hu_0,T(0))
\]
lie in the same $p$-fiber. Only $h$ can carry the first to the second,
but $h(u_0,s)\notin U$. This disproves the transitivity assertion.

\medskip\noindent\emph{The minimal set.}
Every orbit closure contains $0$. Thus the closure $K$ of
the orbit of $0$ is minimal. It lies in $\mathbb P^1(\R)$ and is
infinite, since it contains $\alpha^jB(0)$ for $j\ge0$. The image
$q(\Delta\times K)$ is a closed subset of $X$ by local flat
trivializations. It is proper, and minimality follows by intersecting
any nonempty closed saturated subset of it with the full transverse
fiber over the image of $u_0$. This gives a closed invariant subset
of $K$ that must be all of $K$.
The minimal set projects onto $S$ and has infinite transverse
section, excluding both types of product fiber.
\end{proof}

\subsection{The distance estimate and its scope}\label{app:distance}

The preceding pair of points disproves \cite[Lemma~3.3]{Iv}
independently of the following analysis of its proof. In lines
2193--2199 of \cite{Iv}, intrinsic distances $r_n$ between moving
points of the same leaf are taken to be bounded. A further appeal
to continuity occurs in lines 2225--2228. In the example above choose
$c$ on the positive imaginary axis with $\delta<|c|<R$ and put
\[
 z_n=T^{-1}(\alpha^{-2n}c)\longrightarrow s,\qquad
 A^{2n}T(z_n)=c .
\]
The local change of sheets acts by $T$ on the transversal. The
points $z_n$ approach its pole along the inverse image of a ray.
Varying $c$ over a short radial interval gives an interval of
rescaled limits along this same path. In the disk over $c$ the
section point is $(u_0,c)$, whereas the rescaled lift of $[u_0,z_n]$
is $(a^{2n}hu_0,c)$. Upstairs the distance between points of any
one disk is simply $d_\Delta$ and varies continuously.

To put the tail of the path in the specified starting annulus
as well, first replace $b$ by $a^L b$ for large $L$. This makes
$|B(0)|<|B^{-1}(\infty)|$ without changing the pole of $B$.
For large $m$ take the initial radius to be $R|s|$ before
rescaling. Then $|s|=1$ in the rescaled coordinate and $|T(0)|<1$.
Join $0$ in $D\setminus\{s\}$ to a point on the tail of
$T^{-1}(ir)$ as $r\to\infty$. This tail lies in
$\delta<|z|<R$. The disjoint ranges
$\alpha^{-4n}[\delta,R]$ of $r$ give the even subsequence of the
rescalings above.

The points $[u_0,z_n]$ and $[u_0,c]$ lie on the same leaf but
their limits lie on distinct leaves, since $s$ is real and the
group preserves the real circle. Their intrinsic distances tend
to infinity. Otherwise a subsequence would admit connecting paths
of uniformly bounded length. Lifting from $(u_0,z_n)$ gives
endpoints $(g_nu_0,z_n)$ with $z_n=\rho(g_n)c$. The distance
from $u_0$ to $g_nu_0$ in $\Delta$ is bounded, so proper
discontinuity and compactness of closed hyperbolic balls leave
only finitely many $g_n$. A constant subsequence would give
$s=\rho(g)c$, a contradiction.

\medskip\noindent\emph{Consequences.}
Theorem~3.1 of \cite{Iv} uses the word \emph{distance} (lines
2245--2248). If it means
continuity of the infinitesimal metric as defined in that section,
the covering conclusion fails. In particular, the failure of
transitivity prevents the quotient description used in its proof.
Joint continuity of intrinsic distance on the same-leaf relation
with the subspace topology from $X\times X$ is a stronger hypothesis.
It fails even at the diagonal in this example. For $z\ne0$, a path
in the leaf from $[u_0,z]$ to $[u_0,\alpha z]$ lifts from $(u_0,z)$
to $(gu_0,z)$ with $g\ne1$. Thus, even as $z\to0$, its length is
at least $\inf_{g\ne1}d_\Delta(u_0,gu_0)>0$.

More generally, with a continuous positive leafwise metric, contracting
holonomy precludes joint continuity at the diagonal. Nearby distinct
transverse points related by the contraction lie on different plaques
in a fixed flow box. A connecting path must leave that box, at a cost
bounded below uniformly near its center.

The formulation of McQuillan's alternative in \cite{Iv} speaks of
distance (line 1454), while Step~5 of its \S4.2 invokes the covering
conclusion from continuity of the norm (lines 2962--2968). Neither
reading justifies this step. On the infinitesimal reading
Proposition~\ref{pr:tube} contradicts the covering conclusion. On the
joint reading the hypothesis is incompatible with the contracting
holonomy used in the argument. The assertion of
\cite[Theorem~1]{Iv} about $\CP$ remains undecided.

The minimal set above avoids singularities, hence is exceptional
in the sense of \cite[\S1.2]{Iv}. It also contradicts
\cite[Corollary~5]{Iv} under the definition in its \S1.7 taking
all holomorphic foliations on $S\times\mathbb P^1$ (see also
\S4.5 there). We make no claim about a narrower class arising
from a specific autonomous equation.

\subsection{An example with six singularities}\label{app:six}

One might require a singular foliation to have a nonempty singular
set. The following example tests Lemma~3.3 even under this convention.
It does not use the existence theorem of \cite{BDHH}.

\begin{proposition}\label{pr:six}
For every $\eta>0$ the projectivization of
\begin{equation}\label{eq:log}
 dY=-i\eta\left(H\frac{dx}{x}+K\frac{dx}{x-1}\right)Y,\qquad
 H=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 K=\begin{pmatrix}0&1\\1&0\end{pmatrix}
\end{equation}
extends to a holomorphic foliation on $\mathbb P^1\times\mathbb P^1$
with exactly six reduced singularities. There is a transverse disk
$D$ with contracting holonomy at its center, whose saturation is
$P_D=(\mathbb P^1\setminus\{0,1,\infty\})\times\mathbb P^1$.
All leaves meeting $D$ are hyperbolic, with smooth leafwise
Poincar\'e metric on $P_D$. The expanded domain is Hausdorff and
Rothstein, yet its projection onto $P_D$ is not a covering and its
automorphisms over $P_D$ fail to act transitively on some fiber.
\end{proposition}

\begin{proof}
In the fiber coordinate $z=Y_1/Y_2$ a generator is
\[
 V=x(x-1)\partial_x-i\eta\big(2(x-1)z+x(1-z^2)\big)\partial_z.
\]
Near $x=\infty$ set $t=1/x$ and use
\[
 tV=-t(1-t)\partial_t-i\eta\big(2(1-t)z+1-z^2\big)\partial_z.
\]
In the chart $w=1/z$ the vertical coefficient $f(z)$ becomes
$-w^2 f(1/w)$. Thus the three fibers over $0,1,\infty$ are invariant
and the singularities, listed by their $z$-coordinates in that order,
are
\[
 \{0,\infty\},\qquad \{-1,1\},\qquad \{1-\sqrt{2},1+\sqrt{2}\}.
\]
The linearizations are triangular. The horizontal eigenvalues on
these fibers are respectively $-1,1,-1$, and the vertical eigenvalue
pairs are $\pm2i\eta$, $\pm2i\eta$ and $\pm2\sqrt{2}\,i\eta$. Thus all
six singularities are reduced. The differential of the first projection
on the tangent line bundle of the foliation vanishes simply on the
three invariant fibers and nowhere else. Hence the canonical bundle
of the foliation is $\mathrm{pr}_1^*\mathcal O(1)$ and is nef.

Put $S^\circ=\mathbb P^1\setminus\{0,1,\infty\}$ and
$\lambda=2\pi\eta$. The positive local monodromies of
\eqref{eq:log} at the three punctures have respective eigenvalue pairs
\[
 e^{\pm\lambda},\qquad e^{\pm\lambda},\qquad e^{\pm\sqrt{2}\lambda}.
\]
Indeed, in an angular parameter on a shrinking circle, the coefficient
matrix converges uniformly to $i$ times the residue. The transport
therefore converges to the exponential of $2\pi i$ times the residue.
Changing the radius and connecting path only conjugates the monodromy,
so the characteristic polynomial is unchanged. At infinity we use
$t=1/x$ to orient the loop positively. In this coordinate the matrix
one-form in parentheses has residue $-(H+K)$, whose square is $2I$.

Choose positive based peripheral loops around $0,1,\infty$ whose
concatenation is null-homotopic. Transport along this concatenation
is the identity in $\mathrm{SL}(2,\C)$.
If the first two monodromies shared an eigenline, the third
would preserve it as well. On this line the product of the three
positive eigenvalues would be one, forcing
$(\pm1\pm1\pm\sqrt{2})\lambda=0$, which is impossible.

In a flat frame over the universal cover $\Delta$ of $S^\circ$ write
\[
 q:\Delta\times\mathbb P^1\longrightarrow S^\circ\times\mathbb P^1,
 \qquad [u,\zeta]=q(u,\zeta),\qquad \Gamma=\pi_1(S^\circ).
\]
As in Proposition~\ref{pr:tube}, let $\rho$ denote the transverse
action of $\Gamma$ in this frame. Its image contains the projective
holonomies and their inverses. Diagonalize the first monodromy at the
base point. Then there are $a,b\in\Gamma$ such that
\[
 A=\rho(a):\zeta\longmapsto e^{-2\lambda}\zeta,\qquad
 B=\rho(b),\qquad B\{0,\infty\}\cap\{0,\infty\}=\varnothing .
\]
Indeed, take for $B$ a large power of the second projective monodromy.
Its attracting and repelling points are both distinct from $0,\infty$.

Fix $u_0\in\Delta$ and a small disk $D$ about $\zeta=0$ in the
transversal $\zeta\mapsto[u_0,\zeta]$. Choose the auxiliary Riemannian
metric to be a flat product near $[u_0,0]$ in these coordinates,
so that $D$ is a geodesic disk. The central leaf has contracting
holonomy. Every orbit enters $D$ by iteration of $A$, applying $B$
first at infinity. Since the three omitted fibers are invariant,
$P_D=S^\circ\times\mathbb P^1$. Each leaf there covers $S^\circ$,
so the leafwise metric is the pullback of its Poincar\'e metric
under $\mathrm{pr}_1$. The regular parts of the omitted fibers are
parabolic leaves disjoint from $D$. Lemma~3.3 of \cite{Iv} requires
hyperbolicity only for the leaves meeting $D$.

Here $q$ is the universal covering of the open saturation $P_D$.
The path coordinates, annular gluing and Rothstein argument of
Proposition~\ref{pr:tube} use neither compactness of the base nor
\cite{BDHH}. They give the Hausdorff Rothstein domain
$\Delta\times\C$ with projection $p=q|_{\Delta\times\C}$ and the
disk metric on every horizontal slice, continuous upstairs.
Together with the contracting holonomy and hyperbolic leaves over
$D$, these verify the hypotheses of \cite[Lemma~3.3]{Iv}.
Again the lift of
$[u_0,\tau/(1-\tau)]$ from $(u_0,0)$ escapes as $\tau\to1$,
so $p$ is not a covering.

Take $h=a^m b a^{-m}$ and $T=\rho(h)$ with $m$ large. Then
$(u_0,0)$ and $(hu_0,T(0))$ lie in $\Delta\times D$ and in one
$p$-fiber. Only $h$ can carry the first to the second under the deck
action, which is free on the first factor even if $\rho$ has a kernel.
Since $T(\infty)\ne\infty$, the description of $\operatorname{Aut}_p$
in Proposition~\ref{pr:tube} rules out such an automorphism.
This contradicts the conclusion of \cite[Lemma~3.3]{Iv}.
\end{proof}

As in Section~\ref{app:distance}, the pairs $[u_0,\zeta]$ and
$[u_0,e^{-2\lambda}\zeta]$ show that intrinsic leafwise distance on
$P_D$ is not jointly continuous. This example contradicts
\cite[Theorem~3.1]{Iv} only on the infinitesimal reading. It has no
bearing on \cite[Corollary~5]{Iv} or on the plane conjecture.
It is consistent with \cite[Corollary~1]{Iv}. Every leaf over
$S^\circ$ projects onto $S^\circ$, so its closure meets an invariant
fiber by compactness. If it meets that fiber at a regular point,
saturation gives the entire punctured fiber, whose closure contains
the two singularities.

\section*{Use of AI}
OpenAI Codex assisted substantially with the mathematical arguments,
the literature search, drafting and revision. Claude Opus 5.5 was
used for adversarial proof checks and prior-art searches, including
a separate check of the example with six singularities. Claude Code
also used Claude Haiku 5.5 for web searches. Gemini reviewed earlier drafts.

\clearpage
\begingroup\fontsize{9.5}{11.2}\selectfont

\endgroup
\end{document}